\documentclass[11pt,reqno]{amsart}
\usepackage{amssymb,microtype}
\usepackage[letterpaper,textwidth=5.95in,textheight=8.79in,centering]{geometry}
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{
  pdftitle={Nilpotence and radicals under Hopf algebra actions},
  pdfauthor={Kevin Cui},
  pdfsubject={Associative algebras and Hopf actions},
  pdfkeywords={Jacobson radical, smash product, invariants, finite groups, fusion categories}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\id}{id}
\newcommand{\one}{\mathbf{1}}
\newcommand{\C}{\mathbb C}
\newcommand{\doiref}[1]{\href{https://doi.org/#1}{\textup{doi:}\nolinkurl{#1}}}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{\textup{arXiv:}\nolinkurl{#1}}}
\title[Nilpotence and radicals under Hopf algebra actions]{Nilpotence and radicals under Hopf algebra actions}
\author[Kevin Cui]{Kevin Cui}
\date{December 28, 2026}
\thanks{Kevin Cui, ORCID \href{https://orcid.org/0009-0000-7935-6525}{0009-0000-7935-6525}. See the AI use declaration at the end.}
\begin{document}
\begin{abstract}
Let $H$ be a finite-dimensional semisimple Hopf algebra of dimension
$N$ acting on an associative algebra $A$ over an arbitrary field.
We prove that if $(A^H)^d=0$, then $A^{Nd}=0$. If $I$ is an ideal of $A^H$ with
$I^d=0$, the ideal $J$ it generates in $A$ satisfies
$J^{N(d-1)+1}=0$. Both exponents are optimal. The proof
counts invariant components along tensor products and gives a
corresponding bound in every fusion category.
We also prove that the Jacobson radical of $A^H$ is the
intersection of $A^H$ with the Jacobson radical of $A$.
In a module category over a fusion category, the action of each
nonzero object preserves and reflects the categorical Jacobson radical.
The Jacobson and prime radicals are stable under
every finite-dimensional cosemisimple Hopf action. We give
radical formulas for smash products and a quantitative proof of
the Cohen--Fishman semiprimeness assertion. Further consequences
include nilpotent ideals of finite codimension and a sharp
bound for standard identities of semiprime algebras.
\end{abstract}
\maketitle

\section{Introduction}

Let a finite group $G$ act by automorphisms of a ring $R$.
If the fixed subring is zero, how long a product must vanish in
$R$? Assuming that $R$ has no additive $|G|$-torsion, Bergman and
Isaacs \cite{BI} proved nilpotence and obtained the bound $|G|$
for solvable groups. We obtain that bound for every finite group. In fact, writing
$\operatorname{tr}_G(x)=\sum_{g\in G}g(x)$, we prove
\[
           \operatorname{tr}_G(R)^d=0
                      \quad\Longrightarrow\quad R^{d|G|}=0 .
\]
The ring need not be unital. For example, take the ideal $(x)$ in
$\C[x]/(x^{dN})$ and let a cyclic group of order $N$ scale $x$
by the $N$th roots of unity. All nonzero invariant monomials
have degree at least $N$, while $x^{dN-1}$ survives if $dN>1$. Proposition~\ref{prop:solv}
gives sharpness for each solvable group individually.

A closely related question asks whether a radical of an algebra
is stable under an action. For groups this is automatic for the
Jacobson and prime radicals, since each group element acts by
an automorphism. For a Hopf algebra the individual operators may fail
to preserve products. Stability then becomes a substantive question
even for gradings by finite groups.

\subsection{Main results}
Throughout, $K$ denotes a field. All Hopf algebras in the statements
below are finite-dimensional over $K$. We allow arbitrary dimension
for the associative algebras on which they act. For a left
$H$-module algebra $A$ let
\[
                   A^H=\{a:h\cdot a=\varepsilon(h)a
                                   \text{ for every }h\in H\}.
\]
Write $A^\sharp$ for the unitization, and write $I^d=0$ to say that
every product of $d$ elements of $I$ is zero. Ideals are two-sided
unless specified otherwise.

\begin{samepage}
\begin{theorem}\label{thm:intro-nil}
Let $H$ be semisimple of dimension $N$ and $A$ a possibly nonunital
$H$-module algebra.
\begin{enumerate}
\item If $(A^H)^d=0$, then $A^{Nd}=0$.
\item If $I$ is an ideal of $A^H$ with $I^d=0$, then
$(A^\sharp I A^\sharp)^{N(d-1)+1}=0$.
\end{enumerate}
Both exponents are best possible for every $N,d\ge1$.
\end{theorem}
\end{samepage}

The second bound has a consequence for the smash product.
Suppose $A$ is unital. An ideal of $A\#H$ with $d$th power zero
is contained in $J\#H$ for an $H$-stable ideal $J$ of $A$ with
$J^{N(d-1)+1}=0$. This bound too is sharp.
Consequently $A\#H$ is semiprime if and only if $A$ is
$H$-semiprime, meaning that it has no nonzero nilpotent
$H$-stable ideal.

Write $\mathfrak p$ and $\operatorname{Jac}$ for the prime and
Jacobson radicals, respectively. Recall that $H$ is cosemisimple
if $H^*$ is semisimple.
\begin{theorem}\label{thm:intro-rad}
Let $A$ be a unital $H$-module algebra.
\begin{enumerate}
\item If $H$ is cosemisimple, then $\mathfrak p(A)$ and
$\operatorname{Jac}(A)$ are $H$-stable.
\item If $H$ is semisimple, then
$\operatorname{Jac}(A^H)=A^H\cap\operatorname{Jac}(A)$.
\item If $H$ is both semisimple and cosemisimple, then for either
radical $\mathfrak r$ one has
\[
      \mathfrak r(A\#H)=\mathfrak r(A)\#H,\qquad
      \mathfrak r(A^H)=\mathfrak r(A)\cap A^H .
\]
\end{enumerate}
\end{theorem}
Theorem~\ref{thm:intro-nil} is proved as Theorem~\ref{thm:hopf}.
Theorems~\ref{thm:smash} and~\ref{thm:jac}, together with
Corollaries~\ref{cor:rad} and~\ref{cor:jac}, give the more general
formulas under semisimplicity alone. Distinguishing the two
hypotheses matters over fields of positive characteristic.
For example, the group algebra $K[C_p]$ in characteristic $p$,
graded by its group elements, has a nonzero augmentation radical
containing no nonzero homogeneous element. The acting Hopf algebra
$K^{C_p}$ is semisimple and fails to be cosemisimple.

\subsection{Context}
The problem of improving the nilpotence bound in the
Bergman--Isaacs theorem is discussed in
\cite[Section~2]{BG}. Grzeszczuk \cite{Grz} announced a
characteristic-zero result for vanishing trace and withdrew
that preprint. We use no result from it.
The same bound controls the degrees in noncommutative coinvariant
algebras studied in \cite{ABLL}.

Cohen and Fishman \cite{CF} asked whether a semisimple Hopf
algebra acting on a semiprime algebra always gives a semiprime
smash product. The relations with invariant ideals and radical
stability are described by Montgomery \cite{MontReport} and
Lomp \cite{Lomp}. Important cases include Noetherian algebras
\cite{SV} and algebras satisfying polynomial identities \cite{LM}.
For the Jacobson radical, Linchenko, Montgomery and Small
\cite{LMS} proved stability results using finite-dimensional
irreducible representations. Skryabin \cite{Sk} treated
Noetherian module algebras under cosemisimple actions.

A recent anonymous preprint \cite{Ai} gives a proof of the
$H$-semiprime version of the Cohen--Fishman assertion via the
existence of a uniform nilpotence exponent when $A^H=0$.
It uses a count of simple sections in flags of modules.
Here we give a separate quantitative proof, determining sharp
exponents for every $d$. The Jacobson radical argument proceeds
independently of the nilpotence estimate.

\subsection{Two dimension arguments}
The common operation in the proofs is tensoring with the regular
representation and separating the invariant part. In a tensor product
of length $m$, simultaneous invariance at two prefixes forces
an invariant factor on the intervening interval. For complex group
representations the number of invariant prefixes can be counted by
orthogonal projections. Section~\ref{sec:finite} illustrates this
calculation on the interval Cayley graphs of \cite{BG}.
Section~\ref{sec:paths} replaces orthogonality by a dimension
estimate on \emph{all subobjects} of a tensor product.
Lemma~\ref{lem:tensor} shows why that estimate persists after
tensoring, even for subobjects which do not split across the new
factor. This yields Theorem~\ref{thm:intro-nil} and its extension
to fusion categories.

For the Jacobson radical the relevant operation is elimination of
an invertible matrix block. Tensoring replicates a putative kernel
$N$ times. Eliminating the invariant coordinates increases the
number of remaining coordinates by a factor of at most $N-1$.
The projection on kernel vectors preserves a fixed finite-dimensional
space of coefficients, even when the simple module in question
has infinite dimension. Section~\ref{sec:module} gives an intrinsic
version for any additive module category over a fusion category.
It also identifies left and right annihilator radicals for arbitrary
ind-algebras in finite tensor categories, in connection with
\cite{CS,CSZ}.

The last two sections give further applications. Theorem~\ref{thm:almost}
extends Makarenko's finite-codimension result \cite{Mak} from
solvable group actions to arbitrary semisimple Hopf actions.
Theorem~\ref{thm:pi} gives a sharp factor $N$ in the transfer
of standard identities to semiprime algebras.

\section{The finite group calculation}\label{sec:finite}

The counting argument has a short orthogonal version. It explains
the factor $|G|$ and gives a spectral estimate for the graphs of
Bagi\'nski and Grzeszczuk \cite[Section~2]{BG}. We include it to
motivate the algebraic proof, which works in positive characteristic
as well.

Let $G$ have order $N$, put $n=m+1$, and assign to $g\in G^m$
the increments
\[
       z_i=g_{i-1}^{-1}g_i\quad(1\le i\le n),\qquad
                         g_0=g_n=1 .
\]
This is a bijection onto the subset $\Omega\subseteq G^n$ defined by
$z_1\cdots z_n=1$. Extend any complex function $f$ on $G^m$ by zero
off $\Omega$ to obtain $F$. We use counting measure. Let $D_i$
be averaging in the $i$th coordinate on $G^n$. The $D_i$ are
commuting orthogonal projections and
\begin{equation}\label{eq:average}
                      \|D_iF\|^2=\frac1N\|F\|^2.
\end{equation}
Indeed every coordinate line contains just one point of $\Omega$.

If $i_0<\cdots<i_d$, fixing the increments outside those positions
fixes the initial and final segments of the $g$ sequence. In each
of the $d$ intervals $[i_{a-1},i_a)$ the $g$'s may be multiplied
on the left by an arbitrary common element, independently from one
interval to another. This describes all completions in $\Omega$.

Suppose now that $G$ acts on a complex algebra $A$ with
$(A^G)^d=0$. For $a_1,\ldots,a_m\in A$ and $\varphi\in A^*$ take
\[
                f(g)=\varphi\big(g_1(a_1)\cdots g_m(a_m)\big).
\]
The description of the completions shows
$D_{i_0}\cdots D_{i_d}F=0$, since the consecutive intervals give
$d$ invariant factors. Hence on every simultaneous eigenspace
occurring in $F$ at most $d$ projections act as the identity. By
\eqref{eq:average},
\[
            \frac nN\|F\|^2=\sum_i\|D_iF\|^2\le d\|F\|^2 .
\]
When $m\ge Nd$, this forces $F=0$. Evaluation at the identity
gives $A^{Nd}=0$.

\subsection{A spectral consequence}
The interval Cayley graph $\mathcal G_m(G)$ on $G^m$ joins two words
when one is obtained from the other by simultaneous left multiplication
by one nonidentity element on one nonempty interval. Write $A_m$ for
its adjacency matrix.

\begin{samepage}
\begin{proposition}\label{prop:spectrum}
Let $n=m+1=qN+a$, $0\le a<N$. Then
\begin{equation}\label{eq:spec}
        \lambda_{\min}(A_m)\ \ge\
               -\frac{n(N-1)}2+\frac{a(N-a)}2 .
\end{equation}
Equality holds for abelian $G$. In particular the least eigenvalue
is strictly greater than $-\binom n2$ for $m\ge N$.
\end{proposition}
\end{samepage}
\begin{proof}
Let $P_{ij}$ average over left multiplication on $[i,j)$ in $G^m$.
The description above gives
$\|D_iD_j F\|^2=\|P_{ij}f\|^2/N$. Indeed for every choice of
the other increments, there are $N$ completions on the slice
and $N^2$ in the ambient product. Moreover,
$\binom n2\,\id+A_m=N\sum_{i<j}P_{ij}$.

For $f$ of norm one, assign probability to each simultaneous
eigenspace equal to the squared norm of the corresponding component
of $F$. Let $Z$ count the projections acting as the identity.
Then $\mathbb E Z=n/N$ and
\[
 \left\langle f,\left(\binom n2\,\id+A_m\right) f\right\rangle
    =N^2\mathbb E\binom Z2
    \ \ge\ N^2\left(\binom q2+\frac{qa}{N}\right).
\]
The inequality follows from $(Z-q)(Z-q-1)\ge0$. Rearranging gives
\eqref{eq:spec}. The right side before rearrangement is positive for
$n>N$.

For abelian $G$, take a character of $G^m$ with coordinate characters
$\chi_1,\ldots,\chi_m$. An interval average acts as the identity
exactly when the corresponding two partial products of the
$\chi_i$ agree, counting the empty product. Choose the $n$ partial
products to visit each of the $N$ characters $q$ or $q+1$ times,
starting at the identity. The number of equal pairs is then
$N\binom q2+qa$, giving equality.
\end{proof}

\section{An inequality in a fusion category}\label{sec:paths}

We give the argument with Frobenius--Perron dimensions. Readers
interested in finite groups can take all objects to be finite-dimensional
representations and all dimensions to be ordinary vector space
dimensions. The only representation-theoretic identities used in the
proof are recorded below.

Let $\mathcal C$ be a fusion category over an algebraically closed
field. Fix a set $\mathcal S$ of representatives of the simple objects
containing the unit $\one$. Write $|X|=\operatorname{FPdim} X$,
$d_S=|S|$ and $D=\sum_{S\in\mathcal S} d_S^2$. Let $p_X$ denote the
canonical projection onto the unit isotypic component of $X$.
It is the identity on copies of $\one$ and zero on all other
simple summands. It is therefore central in $\operatorname{End}(X)$
and natural in $X$.
For the two facts we use about Frobenius--Perron dimensions see
\cite{EGNO}. They are additive, multiplicative and invariant under
duality. Also, in the real Grothendieck ring,
\begin{equation}\label{eq:regular}
    \left(\sum_S d_S[S]\right)[V]=|V|\sum_S d_S[S],
    \qquad
    \sum_S d_S\,|p_{S\otimes E}(S\otimes E)|=|E|.
\end{equation}
Indeed, the multiplicity of $T$ in $S\otimes V$ is the multiplicity
of $S$ in $T\otimes V^*$ for a suitable dual. Summing with weights
$d_S$ proves the first identity. Take the coefficient of the unit
for the second. All inequalities of dimensions are over the real
numbers, independently of the ground characteristic. We suppress
associativity isomorphisms.

For semisimple Hopf algebras the sum in \eqref{eq:regular} represents
the regular module.

\subsection{An estimate preserved by tensoring}
Suppose $Y$ is an object and for each $S\in\mathcal S$ we have
a finite list of subobjects $P_{S,h}\subseteq S\otimes Y$.
For $E\subseteq Y$ define
\[
                 w(E)=\sum_{S,h}d_S
                           |P_{S,h}\cap(S\otimes E)|.
\]
\begin{lemma}\label{lem:tensor}
If $w(E)\le c|E|$ for every subobject $E\subseteq Y$, then
for any object $V$ and \emph{every} subobject $E\subseteq Y\otimes V$,
\begin{equation}\label{eq:tensor}
    \sum_{S,h} d_S
      |(P_{S,h}\otimes V)\cap(S\otimes E)|\le c|E|.
\end{equation}
\end{lemma}

\begin{proof}
Let $F(V)$ be the maximum of the left side of \eqref{eq:tensor}
minus $c|E|$. The possible dimensions form a finite set by finite
length. Taking $E=0$ gives $F(V)\ge0$ and the hypothesis gives
$F(\one)=0$.

The function $F$ is additive on direct sums.
The direct sum of two maximizers proves one inequality. For the
other, given $E\subseteq Y\otimes(V\oplus V')$, let $E_0$ be its
intersection with the first summand and $E_1$ its projection to
the second. We have $|E|=|E_0|+|E_1|$. In each term of the sum,
projection to the second summand has kernel the corresponding
intersection for $E_0$ and image contained in the intersection for
$E_1$. This gives $F(V\oplus V')\le F(V)+F(V')$.

Tensoring a maximizer for $X$ on the right by $V$ gives
$F(X\otimes V)\ge |V|F(X)$ by exactness of tensor product.
On the other hand, additivity and \eqref{eq:regular} give
\[
       \sum_{S}d_S\big(F(S\otimes V)-|V|F(S)\big)=0.
\]
Each summand is nonnegative. Taking $S=\one$ gives $F(V)=0$.
\end{proof}

\subsection{Consecutive invariant factors}
Fix objects $V_1,\ldots,V_m$. Put $W_i=V_1\otimes\cdots\otimes V_i$
and $W_0=\one$. For $0\le a<b\le i$ let $p_{a,b}$ act on $W_i$
by projecting $V_{a+1}\otimes\cdots\otimes V_b$ to its unit
isotypic component and acting as the identity elsewhere.

\begin{theorem}\label{thm:interval}
Let $d\ge1$ be an integer. If $m\ge\lfloor dD\rfloor$, then
\begin{equation}\label{eq:images}
     W_m=\sum_{0\le i_0<\cdots<i_d\le m}
             \im(p_{i_0,i_1}p_{i_1,i_2}\cdots p_{i_{d-1},i_d}).
\end{equation}
The $d$ intervals in each term are nonempty and consecutive.
The prefix and suffix outside them are unrestricted.
\end{theorem}

\begin{proof}
First we prove the common kernel of the displayed products is
zero. Denote this kernel on $W_i$ by $Y_i$, taking $Y_i=W_i$
if $i<d$. Since the conditions up to $i-1$ still apply at $i$,
\begin{equation}\label{eq:prefix}
                        Y_i\subseteq Y_{i-1}\otimes V_i .
\end{equation}

For each $S\in\mathcal S$ consider $S\otimes W_i$. At every cut
$j=0,\ldots,i$ act by the projection $p_{S\otimes W_j}$ on the
prefix including $S$, extended by the identity on the remaining
factors. Denote this endomorphism by $e_j$. These projections
commute. For $a<b$, the shorter projection acts by an endomorphism
of $S\otimes W_b$ and the longer one is central there.
Moreover,
\begin{equation}\label{eq:hit}
      e_a e_b=e_a(\id_S\otimes p_{a,b}).
\end{equation}
Indeed, on the image of $e_a$ the first $a$ factors together with
$S$ form a sum of copies of the unit, and on the kernel of $e_a$
both sides vanish.

Let $P_{S,i,h}$ be the sum of the simultaneous eigenspaces on which
at most $h$ of $e_0,\ldots,e_i$ act as the identity. Set
$P_{S,i,-1}=0$. Commuting idempotents split simultaneously in every
characteristic. If $d+1$ distinct projections are applied, their
product equals the first projection times the $d$ consecutive
interval projections in \eqref{eq:hit}, by removing the last
projection first. Thus
\begin{equation}\label{eq:cap}
                   S\otimes Y_i\subseteq P_{S,i,d}.
\end{equation}

For $E\subseteq Y_i$ put
\[
          w_i(E)=\sum_{S}d_S\sum_{h=0}^{d}
                   |P_{S,i,h}\cap(S\otimes E)|.
\]
We claim
\begin{equation}\label{eq:amortize}
       D|E|\ \le\ w_i(E)\ \le\ \big((d+1)D-i-1\big)|E|.
\end{equation}
The lower bound is the term $h=d$, by \eqref{eq:cap}.
At $i=0$ the only projection acts as the identity precisely for
$S=\one$. Hence the upper bound is an equality there.

Suppose the upper bound holds at $i-1$. Before imposing the last
projection, use
\[
                 Q_{S,h}=P_{S,i-1,h}\otimes V_i .
\]
By Lemma~\ref{lem:tensor} and \eqref{eq:prefix},
\begin{equation}\label{eq:before}
     \sum_S d_S\sum_{h=0}^d |Q_{S,h}\cap(S\otimes E)|
                        \le \big((d+1)D-i\big)|E|.
\end{equation}
Here the subobjects used in the lemma on $Y_{i-1}$ are the
intersections of $P_{S,i-1,h}$ with $S\otimes Y_{i-1}$.
Exactness allows these intersections to be taken before tensoring.

The last projection $e_i$ preserves every subobject of $S\otimes W_i$.
On its kernel, the contribution at level $h$ stays unchanged.
On its image the level $h$ term becomes the old level $h-1$ term.
After summation over $h$, the loss is precisely the unit component
of $Q_{S,d}\cap(S\otimes E)$, which equals the unit component of
$S\otimes E$ by \eqref{eq:cap} and $P_{S,i,d}\subseteq Q_{S,d}$.
Its weighted sum over $S$ is $|E|$ by \eqref{eq:regular}.
Subtracting from \eqref{eq:before} proves the claim.

Taking $i=m$ and $E=Y_m$ in \eqref{eq:amortize} gives $Y_m=0$
when $m+1>dD$. To pass from kernels to images, apply the same
argument to the reversed list of duals. Duality takes each
product of projections to the corresponding product on the
reversed intervals. The dual of the quotient by the sum of
the images is therefore zero.
\end{proof}

\section{Nilpotence and extension of ideals}\label{sec:transfer}

For a possibly nonunital associative algebra object $A$ in
$\mathcal C$, let $A_0$ be the ordinary algebra
$\operatorname{Hom}(\one,A)$ with the multiplication induced by $A$.
For a subobject $L$ write $L^j$ for the image of the $j$-fold
product of $L$. For an ordinary algebra we use the same notation
for spans of products.

\begin{corollary}\label{cor:category}
If $A_0^d=0$ then $A^{\lfloor dD\rfloor}=0$.
If $I\subseteq A_0$ is a two-sided ideal with $I^d=0$, the ideal
of $A$ generated by the corresponding copies of the unit has
power $\lfloor(d-1)D\rfloor+1$ equal to zero.
\end{corollary}
\begin{proof}
In \eqref{eq:images} take every $V_i=A$ and multiply.
Each of the consecutive invariant subobjects maps into the
unit component of $A$. Their product vanishes by hypothesis.

For the second assertion work in the unitization if necessary.
The case $d=1$ is immediate. Put $m=\lfloor(d-1)D\rfloor$ and
take fixed $b_0,\ldots,b_m\in I$. It suffices to show that
the following morphism on $A^{\otimes m}$ vanishes, written
in multiplication notation,
\begin{equation}\label{eq:interleave}
                        b_0x_1b_1\cdots x_m b_m .
\end{equation}
Apply Theorem~\ref{thm:interval} with $d-1$ to the $x$ factors.
On the invariant component of an interval $(a,b]$, the product
$x_{a+1} b_{a+1}\cdots b_{b-1}x_b$ has values in the unit component,
since each insertion is a morphism from the unit. Appending
$b_b$ gives a value in $I$. The $d-1$ consecutive intervals,
preceded by the fixed element at their left boundary, therefore
give zero. This argument holds separately on every copy of the
unit in each interval.
\end{proof}

\subsection{Hopf module algebras over arbitrary fields}
Let $H$ be a finite-dimensional semisimple Hopf algebra over $K$,
with coproduct $\Delta$, counit $\varepsilon$ and antipode
$\mathcal S_H$. A left $H$-module algebra $A$ is an associative
algebra with $H$-linear multiplication, using the diagonal action
on $A\otimes A$. When a unit is specified we assume it is invariant.
We use Sweedler notation with the summation implicit.

\begin{theorem}\label{thm:hopf}
Put $N=\dim_K H$. For any left $H$-module algebra $A$, of
arbitrary dimension and possibly without identity, one has
\begin{align}
       (A^H)^d=0 &\ \Longrightarrow\ A^{Nd}=0 ,
          \label{eq:whole}\\
       I\triangleleft A^H,\quad I^d=0
         &\ \Longrightarrow\ (A^\sharp I A^\sharp)^{N(d-1)+1}=0 ,
          \label{eq:induce}
\end{align}
where $A^\sharp$ denotes the unitization. Both exponents are best
possible for each $N,d\ge1$.
\end{theorem}
\begin{proof}
Over an algebraically closed field the category of finite-dimensional
$H$-modules is a fusion category with Frobenius--Perron dimensions
given by vector space dimensions and $D=N$. Over the original field,
semisimplicity gives a normalized integral $\Lambda$, characterized
by $h\Lambda=\varepsilon(h)\Lambda$ and $\varepsilon(\Lambda)=1$.
It remains a normalized integral after extension of scalars, so
the extended Hopf algebra is semisimple by Maschke's theorem for
Hopf algebras \cite{Mont}. The projection $\Lambda$ to invariants
commutes with extension of scalars. Consequently
\eqref{eq:images} holds over $K$ for finite-dimensional $H$-modules,
as it does over the algebraic closure.

For an arbitrary product with inputs $a_i\in A$, apply that identity
to the finite-dimensional modules $V_i=H\cdot a_i$. Equivariance
of multiplication gives the first conclusion just as in
Corollary~\ref{cor:category}. In the second assertion use
\eqref{eq:interleave} with $x_i$ in the unitization and $V_i=H\cdot x_i$.
The resulting ideal is $H$-stable since its generators are invariant.

For sharpness take the function Hopf algebra $K^{C_N}$ on the cyclic
group of order $N$. Its module algebras are $C_N$-graded algebras,
and invariants form the component of degree zero. For
\eqref{eq:whole} use the positive-degree ideal in $K[x]/(x^{Nd})$
with $x$ of degree $1$ modulo $N$. For \eqref{eq:induce} take
the upper triangular matrices of size $Nd$. Label the indices by
$0,\ldots,N-1$ with each label repeated $d$ times consecutively,
and give $E_{ij}$ the degree of label $i$ minus label $j$.
The invariant algebra is a product of $N$ upper triangular
algebras of size $d$. Let $I$ be the product of their strictly
upper triangular ideals. For $d>1$, take all $N(d-1)$ successive
matrix units within the blocks in order, inserting the single
connecting matrix unit at each block boundary. Their product is
$E_{1,Nd}\ne0$ and belongs to $(AIA)^{N(d-1)}$. The exponent one
at $d=1$ is immediate.
\end{proof}

For a group algebra $K[G]$ in characteristic prime to $|G|$,
\eqref{eq:whole} is a bound for the action of a finite group by
automorphisms. Both sharpness examples also work for actions of
the cyclic group over $\C$, by letting a generator act on degree
$j$ as the scalar $\exp(2\pi\mathrm i j/N)$.

\begin{corollary}\label{cor:ring}
Let a finite group $G$ of order $N$ act by automorphisms of an
associative ring $R$ with no additive $N$-torsion. If
$\operatorname{tr}_G(R)^d=0$, where
$\operatorname{tr}_G(x)=\sum_{g\in G}g(x)$, then $R^{Nd}=0$.
\end{corollary}
\begin{proof}
We justify the integral assertion. In the free $\mathbb Z[1/N]$-module
on the $N^{Nd}$ words of length $Nd$ having at each position a
letter from the regular $G$-set, use the same interval maps as in
\eqref{eq:images}, with projections given by averaging. Their
images sum to the full module. Indeed the cokernel is finitely
generated and becomes zero modulo every prime not dividing $N$
by Theorem~\ref{thm:interval} and the preceding base-change argument.
It is zero by localization and Nakayama's lemma.
Apply the identity to the ring $R[1/N]$, into which $R$ embeds.
Send the letter $g$ in position $i$ to $g(a_i)$ for arbitrary
$a_i\in R$. Each averaged interval gives a trace divided by $N$,
and the product of $d$ such factors vanishes.
\end{proof}

\subsection{Sharpness for each solvable group}\label{sec:solv}
The free algebra also gives examples attaining the index in
Corollary~\ref{cor:ring} for each individual solvable group.

\begin{proposition}\label{prop:solv}
Let $G$ be a finite solvable group of order $N$ invertible in $K$.
For each $d\ge1$ with $Nd>1$ there is a finite-dimensional
$G$-algebra $A$ with $(A^G)^d=0$ and $A^{Nd-1}\ne0$.
\end{proposition}
\begin{proof}
First construct a nonzero function on $G^{N-1}$ whose sum under
simultaneous left translation of any nonempty interval is zero.
For a cyclic group of prime order use a product of $N-1$ copies
of a faithful character over a splitting field. Existence descends
to $K$ since this is a homogeneous system of linear equations over
$K$. Use the constant one on the empty list for the trivial group.

For the induction let $L$ be a proper nontrivial normal subgroup
and put $Q=G/L$. Arrange the $N-1$ positions as $|L|$ blocks of
length $|Q|-1$ separated by $|L|-1$ single positions. On each block
use the function for $Q$ on the quotient coordinates. At each
separator write $g=\ell s(\bar g)$ for a fixed section $s:Q\to G$.
Use the function for $L$ on the ordered list of $\ell$'s. The
product of all these functions is nonzero. An interval within a
block has zero sum by the quotient property. If it contains
separators, first sum over left translations by $L$ in each
coset. These change just the relevant $\ell$ coordinates in the
formula, by a common left translation, giving zero.

Use $d$ copies of the resulting function separated by $d-1$
positions on which the product does not depend. This gives a
nonzero functional on words of length $Nd-1$ in the free
nonunital algebra on the regular $G$-set. It kills every product
containing $d$ consecutive averages of nonempty subwords, since
one of the intervals avoids all separators between the copies.
Take the quotient by the ideal generated by products of $d$
positive-degree invariants. The functional vanishes on its
component of degree $Nd-1$, since orbit sums span the invariant
spaces. Hence this degree survives. Invariants lift by averaging,
so $(A^G)^d=0$, and the upper bound makes the quotient finite
dimensional.
\end{proof}

\begin{corollary}\label{cor:spec-sharp}
Equality in \eqref{eq:spec} holds for every solvable group and
every $m\ge1$.
\end{corollary}
\begin{proof}
Work over $\C$. Split the $n=m+1$ increment positions into $q$
successive blocks of $N$ positions and a last block of $a$ positions
if $a>0$. Each block of $b$ increments has $b-1$ internal vertices.
On these vertices use a nonzero function with the interval property
in the preceding proof, fixing a suffix of the function of length
$N-1$ if $b<N$. Take their product, ignoring vertices between blocks.
For two increment positions in the same block, $D_iD_jF=0$ by the
interval property. Hence the count in the proof of
Proposition~\ref{prop:spectrum} is at most one within each block.
By \eqref{eq:average} its expectation in each full block is one,
so its total takes values only in $\{q,q+1\}$. This gives equality.
\end{proof}

\subsection{Noncommutative coinvariants}
For the action of $S_r$ by permutations of the variables on the
free associative algebra $T=K\langle x_1,\ldots,x_r\rangle$ let
\[
                 C_r=T/\langle(T^{S_r})_+\rangle .
\]
If $r!$ is invertible in $K$, every invariant of positive degree
in the quotient lifts to an invariant of the same degree by
averaging. Hence the nonunital algebra $(C_r)_+$ has zero
invariants. Theorem~\ref{thm:hopf} gives
\[
                            (C_r)_+^{r!}=0 .
\]
Thus every word of degree at least $r!$ vanishes. This improves
the general bound in \cite[Corollary~2.3]{ABLL} for $r\ge5$.
At $r=5$ it gives a first vanishing degree at most $120$,
while \cite[Remark~5.3]{ABLL} gives a lower bound of $18$ in
characteristic zero.

\section{Nilpotent ideals in a smash product}\label{sec:smash}

In this section $A$ is unital. An algebra with an $H$-action is
\emph{$H$-semiprime} if it has no nonzero nilpotent $H$-stable
two-sided ideal. For a subspace $U$ of a module algebra, $H\cdot U$
means the span of its translates. Recall that $A\# H=A\otimes H$
as a vector space, with multiplication
\[
                (a\# h)(b\# g)=a(h_{(1)}\cdot b)\# h_{(2)}g.
\]
We first record an elementary form of descent for ideals.

\begin{lemma}\label{lem:descent}
Let $L$ be any finite-dimensional Hopf algebra acting on a unital
algebra $C$. For the dual action of $L^*$ on $C\# L$ one has
$(C\# L)^{L^*}=C\#1$. An $L^*$-stable ideal of $C\# L$ is precisely
an ideal of the form $J\# L$ with $J$ an $L$-stable ideal of $C$.
Moreover $(J\# L)^s=J^s\# L$ for $s\ge1$.
\end{lemma}
\begin{proof}
The dual action is obtained from the right coaction
$\rho(c\#x)=(c\#x_{(1)})\otimes x_{(2)}$, an algebra map.
Invariance is equivalent to $\rho(z)=z\otimes1$, giving the first
assertion by applying the counit in the middle factor.

An $L^*$-stable ideal $U$ satisfies $\rho(U)\subseteq U\otimes L$.
Write $\rho(z)=z_{(0)}\otimes z_{(1)}$ and set
\[
            p(z)=z_{(0)}(1\#\mathcal S_L(z_{(1)})).
\]
The antipode identity gives $p(c\#x)=\varepsilon(x)c\#1$,
and $p(U)\subseteq U$. Set $J=\{c:c\#1\in U\}$.
Applying $p$ to the first tensor factor of $\rho(z)$ recovers
all coefficients of $z$ in $C$, so $U\subseteq J\#L$.
Right multiplication by $1\#L$ gives the reverse inclusion.
Applying $p$ to $(1\#x)(c\#1)$ shows that $J$ is $L$-stable.
Conversely $J\# L$ is a stable ideal by the product and coaction
formulas. The equality of powers follows by the product formula
in one direction and by placing the $L$ factor last in the other.
\end{proof}

\begin{theorem}\label{thm:smash}
Let $H$ be semisimple of dimension $N$ and let $I$ be an ideal
of $A\# H$ with $I^d=0$. There is a least $H$-stable ideal $J$ of
$A$ satisfying $I\subseteq J\# H$. It satisfies
\begin{equation}\label{eq:smash}
                              J^{N(d-1)+1}=0 .
\end{equation}
The exponent is best possible for every $N,d$.
\end{theorem}

\begin{proof}
Write $B=A\#H$ and $C=B\# H^*$. By Lemma~\ref{lem:descent},
$C^H=B$. The ideal $CIC$ is $H$-stable and its power of order
$N(d-1)+1$ vanishes by \eqref{eq:induce}. Applying the lemma
first to $C$ and then to $B$ gives
\[
                           CIC=(J\# H)\# H^*
\]
for an $H$-stable ideal $J$ of $A$. This ideal has the required
power zero. Intersecting with $B$ gives $I\subseteq J\#H$.
Every other such stable ideal yields a double smash ideal
containing $I$, hence containing $CIC$. This proves minimality.

For sharpness let $H=K^{C_N}$ act trivially on
$A=K[x_1,\ldots,x_N]/(x_1^d,\ldots,x_N^d)$. Then $B=A^N$.
Take the product ideal with $i$th component $(x_i)$.
The least $J$ is $(x_1,\ldots,x_N)$ and
$x_1^{d-1}\cdots x_N^{d-1}\ne0$.
\end{proof}

\begin{corollary}\label{cor:cf}
For finite-dimensional semisimple $H$ the following are equivalent.
\begin{enumerate}
\item $A$ is $H$-semiprime.
\item $A\# H$ is semiprime.
\end{enumerate}
Under these conditions $A^H$ is semiprime and every nonzero
$H$-stable left or right ideal of $A$ has a nonzero invariant.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:smash} gives the first implication. For the converse
a nilpotent stable ideal gives a nilpotent smash ideal. Apply
\eqref{eq:induce} to ideals of $A^H$. Finally, a stable left ideal
$L$ without invariants has $L^N=0$ by \eqref{eq:whole}, whence
$(LA)^N=0$. The right ideal argument is identical.
\end{proof}

The ordinary semiprime case answers the two questions stated in
\cite[Questions~1.1 and~2.14]{Lomp}. The quantitative content is
the optimal power in \eqref{eq:smash}.

\subsection{Prime radicals}
Write $\mathfrak p(C)$ for the prime radical, the least ideal
with semiprime quotient, and $\mathfrak p_L(C)$ for the least
$L$-stable ideal with $L$-semiprime quotient. Such a least ideal
exists by intersection.

\begin{corollary}\label{cor:rad}
For finite-dimensional semisimple $H$,
\[
      \mathfrak p(A\# H)=\mathfrak p_H(A)\# H,\qquad
      \mathfrak p(A^H)=\mathfrak p_H(A)\cap A^H .
\]
If $H^*$ is also semisimple, then $\mathfrak p_H(A)=\mathfrak p(A)$.
\end{corollary}
\begin{proof}
First let $L$ be finite-dimensional with $L^*$ semisimple. Every
nilpotent ideal of an $L$-module algebra $C$ lies in a nilpotent
$L$-stable ideal. Indeed, extend it to $C\# L$ and apply
\eqref{eq:induce} for the $L^*$-action, then use
Lemma~\ref{lem:descent}. Hence $L$-semiprimeness implies
semiprimeness. The largest stable ideal contained in
$\mathfrak p(C)$ has $L$-semiprime quotient, since any stable
ideal nilpotent modulo it maps to zero modulo $\mathfrak p(C)$.
This proves $\mathfrak p(C)=\mathfrak p_L(C)$.

Apply this observation to $L=H^*$ and $C=A\#H$.
The prime radical is $H^*$-stable and so is a smash ideal by
Lemma~\ref{lem:descent}. Corollary~\ref{cor:cf} applied to
stable quotients identifies it with $\mathfrak p_H(A)\# H$.

Finally write $B=A^H$. Invariants commute with stable quotients
by integral averaging. Thus $B/(\mathfrak p_H(A)\cap B)$ is
semiprime by Corollary~\ref{cor:cf}. For the other inclusion let
$K_0$ be the sum of the stable ideals $U$ with $U^H\subseteq
\mathfrak p(B)$. Averaging gives $K_0^H\subseteq\mathfrak p(B)$.
If a stable ideal $U\supseteq K_0$ has a power in $K_0$, then
$U^H$ has a power in $\mathfrak p(B)$, so $U^H\subseteq\mathfrak p(B)$.
It follows that $A/K_0$ is $H$-semiprime and $\mathfrak p_H(A)
\subseteq K_0$, as required.
\end{proof}

\section{Jacobson radicals and a matrix argument}\label{sec:jac}

Write $\operatorname{Jac}(A)$ for the Jacobson radical of a unital
algebra. We now prove the corresponding statements for this radical.
They require a different argument, since its elements need not be
nilpotent. Throughout this section all algebras acted on are unital.

\begin{theorem}\label{thm:jac}
If $H$ is a finite-dimensional semisimple Hopf algebra acting on
$A$, then
\begin{equation}\label{eq:intersection}
                  \operatorname{Jac}(A^H)=A^H\cap\operatorname{Jac}(A).
\end{equation}
There is no finiteness assumption on $A$ or on its simple modules.
\end{theorem}

\begin{proof}
Put $B=A^H$, $I=\operatorname{Jac}(B)$ and $L=AI$. This left
ideal is $H$-stable, and $L\cap B=I$ because averaging is right
$B$-linear. We prove $I\subseteq\operatorname{Jac}(A)$.

Let $M$ be any left $A$-module. For a finite-dimensional left
$H$-module $V$, consider an $H$-linear right $A$-linear endomorphism
$T$ of $V\otimes A$, using the diagonal $H$-action and the right
action on the second factor. Require every matrix entry of $T$
in a basis of $V$ to lie in $L$. This condition is independent of
the basis. Denote by $T_M$ its action on $V\otimes M$, obtained by
tensoring over $A$. We claim
\begin{equation}\label{eq:inject}
                              \ker(1-T_M)=0.
\end{equation}

First, tensor on the left by the regular module $H$, giving
$\id_H\otimes T$. It satisfies the same conditions with
$V$ replaced by $H\otimes V$. If $N=\dim_K H$, then
$H\otimes V$ is the direct sum of $\dim_K V$ copies of the
regular module. Indeed $x\otimes v\mapsto x_{(1)}\otimes x_{(2)}v$
intertwines the action on the first factor alone with the diagonal
action, with inverse $x\otimes v\mapsto
x_{(1)}\otimes\mathcal S_H(x_{(2)})v$. Thus
\[
              H\otimes V=U\oplus V',\qquad
              \dim U=\dim V,\qquad \dim V'=(N-1)\dim V,
\]
where $U$ is the invariant subspace and $V'$ is an $H$-stable
complement. Here the invariants of the regular module have dimension
one, since the trivial module occurs once in a semisimple regular
module.

Write the new endomorphism in blocks as
$\left(\begin{smallmatrix}P&Q\\ R&S\end{smallmatrix}\right)$.
All entries of $P$ are invariant. Indeed its restriction to
$U\otimes1$ has image in $U\otimes B$ by equivariance.
Hence $P$ has entries in $L\cap B=I$. The matrix $1-P$ is invertible
over $B$ by the matrix radical identity. It is an equivariant
automorphism of $U\otimes A$. Elimination gives an endomorphism
of $V'\otimes A$ given by
\[
                          T'= S+R(1-P)^{-1}Q .
\]
It is equivariant and right $A$-linear, and it still has entries
in $L$ since $Q$ is on the right and $L$ is a left ideal.

For every finite-dimensional $K$-subspace $E\subseteq M$ set
\[
                  k(V,T,E)=\dim_K\big(\ker(1-T_M)\cap(V\otimes E)\big).
\]
Projection to the $V'$ coordinates is injective on the kernel of
$1-\id_H\otimes T_M$, because $1-P$ is invertible. It maps that
kernel to the kernel of $1-T'_M$. Crucially, projection acts only on
the finite-dimensional first factor. The subspace $E$ does not grow.
Thus
\[
                         k(V',T',E)\ge N k(V,T,E).
\]
After $j$ repetitions,
\[
                 N^j k(V,T,E)\le (N-1)^j\dim_K V\dim_K E.
\]
This forces $k(V,T,E)=0$. Every vector uses only finitely many
coordinates in $M$, proving \eqref{eq:inject}.

Now suppose $a\in I$ acts nontrivially on some simple left
$A$-module $M$. Choose $v\in M$ with $av\ne0$ and $y\in A$ with
$yav=v$. Put $f=ya\in L$. On $H\otimes A$ define
\begin{equation}\label{eq:lift}
             T(x\otimes c)=x_{(1)}\otimes(x_{(2)}\cdot f)c .
\end{equation}
This is right $A$-linear with entries in $L$, by stability.
It is $H$-linear, since evaluating at $h\cdot(x\otimes c)$ gives
$h_{(1)}x_{(1)}\otimes ((h_{(2)}x_{(2)})\cdot f)(h_{(3)}\cdot c)$,
which is $h\cdot T(x\otimes c)$. But $1_H\otimes v$ is a nonzero
fixed vector of $T_M$, contradicting \eqref{eq:inject}.

For the reverse inclusion, the inverse of an invariant unit in $A$
is invariant, by applying $h$ to the product of the unit and its
inverse. Thus if $a\in B\cap\operatorname{Jac}(A)$, then $1-ba$
is invertible in $B$ for every $b\in B$.
\end{proof}

\begin{corollary}\label{cor:jac}
Let $H$ be any finite-dimensional Hopf algebra acting on $A$.
\begin{enumerate}
\item If $H^*$ is semisimple, then $\operatorname{Jac}(A)$ is
$H$-stable.
\item If $H$ is semisimple, then
\begin{equation}\label{eq:jacsmash}
        \operatorname{Jac}(A\#H)=\operatorname{Jac}_H(A)\# H,
\end{equation}
where $\operatorname{Jac}_H(A)$ is the largest $H$-stable ideal
contained in $\operatorname{Jac}(A)$.
\end{enumerate}
In particular, when $H$ and $H^*$ are semisimple the right side
of \eqref{eq:jacsmash} is $\operatorname{Jac}(A)\# H$.
\end{corollary}
\begin{proof}
For the first assertion apply Theorem~\ref{thm:jac} to $A\#H$
with the dual $H^*$-action. It gives
$\operatorname{Jac}(A)=A\cap\operatorname{Jac}(A\#H)$ under the
natural identification. This contraction is $H$-stable by
\[
            (h\cdot a)\#1=(1\#h_{(1)})(a\#1)
                                     (1\#\mathcal S_H(h_{(2)})).
\]

For the second, apply the first assertion to the dual action.
Lemma~\ref{lem:descent} gives $\operatorname{Jac}(A\#H)=J\#H$
with $J$ stable. If $a\in J$ then $1-ba$ has a right inverse in
$A$ for every $b\in A$, by applying the left $A$-linear projection
$\id\otimes\varepsilon$ to a right inverse in the smash product.
This gives $J\subseteq\operatorname{Jac}(A)$. Conversely, let
$L\subseteq\operatorname{Jac}(A)$ be a stable ideal. Every simple
$A\#H$-module $M$ is finitely generated over $A$ since $A\#H$ is
finite free on the left. Thus $LM\ne M$ by Nakayama's lemma.
As $LM$ is a smash submodule it is zero, so $L\#H$ annihilates
every such $M$.
\end{proof}

\subsection{Hopf--Galois extensions}
For clarity, the same conclusions on semiprimeness and
semiprimitivity hold beyond smash products. Let $C$ be a unital
right $H$-comodule algebra, $B=C^{\mathrm{co}H}$, and assume
the canonical map
\[
      C\otimes_B C\longrightarrow C\otimes H,\qquad
            x\otimes y\longmapsto xy_{(0)}\otimes y_{(1)}
\]
is surjective. In particular this covers Hopf--Galois extensions.
Here $B=C^{H^*}$ for the action dual to the coaction.

\begin{corollary}\label{cor:galois}
If $H$ is finite-dimensional semisimple, then $C$ is semiprime
when $B$ is semiprime and semiprimitive when $B$ is semiprimitive.
If $H^*$ is also semisimple, then
\[
        \mathfrak p(C)=C\mathfrak p(B),\qquad
        \operatorname{Jac}(C)=C\operatorname{Jac}(B).
\]
\end{corollary}
\begin{proof}
We recall why an $H^*$-stable two-sided ideal $U$ of $C$ satisfies
$U=C(U\cap B)$. Choose a nonzero integral $\lambda\in H^*$ with
$h_{(1)}\lambda(h_{(2)})=\lambda(h)1$. By the Frobenius property
of integrals in finite-dimensional Hopf algebras \cite{Mont},
choose $t\in H$ with $\lambda(th)=\varepsilon(h)$ for every $h$.
Lift $1\otimes t$ to a sum $\sum_i x_i\otimes y_i$ under the
canonical map. With $\pi(c)=c_{(0)}\lambda(c_{(1)})$ one has
$\pi(U)\subseteq U\cap B$ and
\[
       \sum_i x_i\pi(y_i u)=u_{(0)}\lambda(tu_{(1)})=u .
\]
This gives the claimed equality.

Every nilpotent ideal of $C$ is contained in a nilpotent
$H^*$-stable ideal, by the proof of Corollary~\ref{cor:rad}.
Its contraction to $B$ vanishes if $B$ is semiprime. Likewise
$\operatorname{Jac}(C)$ is $H^*$-stable by Corollary~\ref{cor:jac}
and its contraction lies in $\operatorname{Jac}(B)$ by
inverse-closedness of the invariants. This proves both implications.
When $H^*$ is semisimple, the two contractions are equal to the
respective radicals by Corollary~\ref{cor:rad} and
Theorem~\ref{thm:jac}. Apply the ideal equality once more.
\end{proof}

\section{Jacobson radicals in module categories}\label{sec:module}

The elimination argument of Section~\ref{sec:jac} does not require a
fiber functor. Its intrinsic form also treats algebras of infinite
length in a fusion category.

Let $\mathcal C$ be as in Section~\ref{sec:paths}. Let $\mathcal M$
be an additive $K$-linear category with a bilinear left action of
$\mathcal C$. We write $XM$ and $Xf$ for the action on objects and
morphisms. No finiteness condition is imposed on morphism spaces of
$\mathcal M$. Recall that the categorical Jacobson radical consists
of the morphisms $f:M\to M'$ such that $1-gf$ is a unit for every
$g:M'\to M$. Equivalently, the matrix with $f$ as its only nonzero
block belongs to the Jacobson radical of $\operatorname{End}(M\oplus M')$,
by block elimination. Such morphisms form a two-sided ideal.

\begin{theorem}\label{thm:module}
For every nonzero $X$ in $\mathcal C$ and every morphism $f$ in
$\mathcal M$, $Xf$ is in the categorical Jacobson radical if and
only if $f$ is.
\end{theorem}

\begin{proof}
By the matrix criterion it suffices for preservation to take
$a\in\operatorname{Jac}(\operatorname{End}(M))$. Suppose
$X_0a$ is outside the radical of $\operatorname{End}(X_0M)$.
There exists $T_0=g_0(X_0a)$ such that $1-T_0$ has no left
inverse. Take the additive $K$-linear functor
\[
  P(Z)=\operatorname{Hom}(X_0M,Z)/
                    \{u(1-T_0):u\in\operatorname{Hom}(X_0M,Z)\}.
\]
The class $v$ of the identity is nonzero and $P(T_0)v=v$.
For each $Y$ in $\mathcal C$ put
\[
    E(Y)=\{P(\alpha M)v:\alpha\in\operatorname{Hom}_{\mathcal C}(X_0,Y)\}
                                                   \subseteq P(YM).
\]
These spaces are functorial for morphisms in $\mathcal C$ and
additive on direct sums. Their dimensions are at most $|X_0||Y|$
by semisimplicity and $d_S\ge1$.

For $T=g(Xa)$, with $g$ any endomorphism of $XM$, define
\[
 \begin{split}
   k(Y,T)&=\dim_K\big(E(Y\otimes X)\cap\ker(1-P(YT))\big),\\
   \kappa(T)&=\sum_{S\in\mathcal S}d_S k(S,T).
 \end{split}
\]
The function $k(-,T)$ is additive. Thus
$\kappa(T)\le D|X_0||X|$ and $\kappa(T_0)>0$.

For each simple $Y$ split $Y\otimes X=\one^{\oplus b_Y}\oplus X_Y$,
where $b_Y$ is the multiplicity of the unit. In $YT=(Yg)((Y\otimes X)a)$
the upper left block is a matrix over the Jacobson radical of
$\operatorname{End}(M)$, since $a$ acts diagonally on the first
summand. Eliminate that summand in $1-YT$, as in
Section~\ref{sec:jac}. The remaining endomorphism has the form
$1-T_Y$ with $T_Y=g_Y(X_Ya)$, since the rightmost factor in both
terms of the Schur complement for $T_Y$ is $X_Ya$.

Apply the action of $S$ and then $P$ to these block operations.
They preserve inverses. The projection to $S\otimes X_Y$ is induced
by a morphism in $\mathcal C$, so it carries the specified finite
subspace into $E(S\otimes X_Y)$. As it is injective on the kernel,
\[
            k(S,T_Y)\ge k(S\otimes Y,T),\qquad
            \kappa(T_Y)\ge d_Y\kappa(T)
\]
by \eqref{eq:regular}. On the other hand
$\sum_Y d_Y|X_Y|=(D-1)|X|$ by the same identity.
Let $\alpha$ be the finite supremum of $\kappa(T)/|X|$ over
$X\ne0$ and all choices of $g$. Then
\[
         D\kappa(T)\le\sum_Y d_Y\kappa(T_Y)
                    \le \alpha(D-1)|X|.
\]
Taking the supremum gives $\alpha=0$, contradicting $\kappa(T_0)>0$.
For reflection, apply a dual of $X$ and take the summand
corresponding to the unit.
\end{proof}

For example, in the setting of \cite[Definition~6.9]{CSZ} this
shows that the module radical equals the ordinary categorical
radical for a fusion category. There is no restriction on the
characteristic. The proof also works for a right action, by reversing
the tensor product.

\subsection{Algebras in the ind-completion}
Let $A$ be a unital associative algebra in
$\operatorname{Ind}(\mathcal C)$. Unlike $A$, each object of
$\mathcal C$ has finite length. All ideals, modules and annihilators
below are internal to $\operatorname{Ind}(\mathcal C)$. The
following result addresses Questions~3.5 and~3.6 in \cite{CS}.

\begin{corollary}\label{cor:ind}
Let $\mathcal C$ be a finite tensor category.
The intersection of the annihilators of all simple right $A$-modules
coincides with the intersection of the annihilators of all simple
left $A$-modules.
If $\mathcal C$ is fusion, these two subobjects also coincide
with the intersection of all maximal right ideals and with the
intersection of all maximal left ideals of $A$.
\end{corollary}
\begin{proof}
For $P$ projective in $\mathcal C$ the free right module
$F_P=P\otimes A$ is projective and finitely generated. Indeed
$\operatorname{Hom}_A(F_P,-)$ is $\operatorname{Hom}(P,-)$ on
underlying ind-objects, which is exact and commutes with directed
unions. Here one can identify the ind-completion of a finite
abelian category with the module category of a finite-dimensional
algebra \cite{EGNO}. In particular every proper submodule of $F_P$
lies in a maximal one. We use the facts that projectives generate,
that tensoring with an object of $\mathcal C$ preserves projectives,
and that duality permutes projectives in a finite tensor category
\cite{EGNO}.

A morphism $f:F_P\to F_Q$ is radical in the category of such free
modules precisely when every morphism $g:F_Q\to L$ to a simple
module kills $f$. Indeed, if $gf\ne0$, then $gf$ is epic and $g$
lifts through it by projectivity. Thus $g(1-fh)=0$ for some $h$,
which is impossible for radical $f$. Conversely, if all such $g$
kill $f$, then every $1-fh$ is epic by maximality and hence has a
right inverse. The right-inverse criterion for the Jacobson radical
gives the assertion.

Fix any morphism $u:X\to A$ with $X$ in $\mathcal C$.
Its image annihilates every simple right module if and only if
all free right module maps induced by
\begin{equation}\label{eq:free}
         P\xrightarrow{\ \beta\ }Q\otimes X
                   \xrightarrow{\ \id_Q\otimes u\ }Q\otimes A
\end{equation}
are radical, for all projective $P,Q$ and all $\beta$.
One direction follows by composing with each $F_Q\to L$.
For the converse, take $P=Q\otimes X$ and $\beta=\id$.
For every $v:Q\to L$, composing with the free extension of $v$
gives $\mu_L(v\otimes u)=0$, with $\mu_L$ the action map.
Such $v$ generate $L$, proving the criterion.

Write \({}^*X\) for the dual with evaluation
\({}^*X\otimes X\to\one\).
Free right and left modules on projectives are contravariantly
equivalent by $P\otimes A\mapsto A\otimes{}^*P$.
On morphisms use the bijection
\[
   \operatorname{Hom}(P,Q\otimes A)
                \simeq\operatorname{Hom}({}^*Q,A\otimes{}^*P)
\]
obtained by identifying both with
$\operatorname{Hom}({}^*Q\otimes P,A)$.
This reverses composition, since both composites multiply the two
$A$ factors in the same order. It sends \eqref{eq:free} precisely
to the left module tests, by the same bijection with $X$ in place
of $A$. The radical is preserved under contravariant equivalence,
so the two annihilator tests agree.

Finally assume $\mathcal C$ is fusion. The free extension
$f_u:X\otimes A\to A$ is radical exactly when $u$ lands in
every maximal right ideal, by the simple quotient criterion.
Then $Q\otimes f_u$ is radical for every $Q$ by
Theorem~\ref{thm:module}, so all tests \eqref{eq:free} hold.
The reverse implication uses $Q=\one$. The left argument is identical.
The fusion hypothesis in this last assertion cannot simply be
dropped, as \cite[Example~3.7]{CS} shows.
\end{proof}

\section{Ideals of finite codimension}\label{sec:almost}

Let $H$ be a finite-dimensional semisimple Hopf algebra over a
field $K$, let $N=\dim_K H$ and let $A$ be an $H$-module algebra.
Let $B=A^H$ and denote the projection to $B$ by $\pi$. It is
given by the action of a normalized integral. Let $I$ be a two-sided
ideal of $B$ with
\[
                 I^d=0,\qquad \dim_K(B/I)=b<\infty .
\]
Write $\tau:A\to B/I$ for $\pi$ followed by reduction modulo $I$.
In general $\tau$ is not multiplicative.

\begin{theorem}\label{thm:almost}
Under these hypotheses there is an $H$-stable two-sided ideal
$J$ of $A$ such that
\[
        J^{Nd(Nd+1)}=0,\qquad
        \dim_K(A/J)\le Nb(1+b)^2\big(1+Nb(1+2Nb(Nd+1))^{2Nd}\big)^2 .
\]
\end{theorem}

The proof uses representatives at successive levels, as in
Makarenko's argument for graded algebras \cite{Mak}. Two points
will matter. A product containing a sufficiently constrained
element has the same image under $\tau$ as a sum of products of
two constrained elements. In a long product of such pairs we
regroup across the pair boundaries. This places just one element
of the highest level at the right end of each interval.

\subsection{From arbitrary products to pairs}
For a subspace $V\subseteq A$ write $\tau(VV)$ for the span of
the images of products of two elements of $V$. Let $A^\sharp$
denote the unitization, with the counit action on the adjoined
scalar summand. We allow $A$ to have an identity already.

\begin{lemma}\label{lem:pairs}
Given an $H$-submodule $V\subseteq A$ of codimension at most $c$,
there is an $H$-submodule $U\subseteq A$ of codimension at most
$Nb(1+b)^2(1+c)^2$ such that
\[
                       \tau(A^\sharp U A^\sharp)\subseteq\tau(VV).
\]
\end{lemma}
\begin{proof}
Choose a complement $C$ to $V$ in $A^\sharp$, of dimension at most
$1+c$. Define two vector subspaces
\[
  L=\{x\in V:\tau(xC)=0\},\qquad
  R=\{y\in V:\tau(Cy)=0\}.
\]
Then $\tau(LA^\sharp)$ and $\tau(A^\sharp R)$ are contained in
$\tau(VV)$. Choose complements $C_L,C_R$ to $L,R$ in $A^\sharp$.
Each complement has dimension at most
$1+c+b(1+c)=(1+b)(1+c)$. For each basis pair $a\in C_L$, $b'\in C_R$ and each element $h$
of a basis of $H$, impose on $u\in A$ the condition
$\tau(a(h\cdot u)b')=0$. These equations define an $H$-submodule $U$
of the asserted codimension bound, since each takes values in
the $b$-dimensional space $B/I$.
In an expression $\tau(xuy)$ split $x$ along $L+C_L$ and $y$
along $R+C_R$. All terms involving $L$ or $R$ have image in
$\tau(VV)$, and the remaining term vanishes.
\end{proof}

\subsection{Representatives of pairs}
Put $t=Nd+1$. Starting with $V_1=A$, construct descending
$H$-submodules $V_1,\ldots,V_t$. At level $i$ choose at most
$b$ pairs $x,y\in V_i$ whose values $\tau(xy)$ form a basis of
$\tau(V_i V_i)$. Let $C_i$ be the sum of the $H$-spans of all
entries chosen through level $i$. Thus $\dim C_i\le 2Nbi$.
Let $D_i\subset A^\sharp$ be the span of products of length
at most $2Nd$ in $C_i$, including the empty product. Then
$\dim D_i\le (1+2Nbt)^{2Nd}$. Define
\[
  V_{i+1}=\{v\in A: \tau(a(h\cdot v))=0
                       \text{ for all }a\in D_i,\ h\in H\}.
\]
These are nested submodules, each of codimension at most
$c=Nb(1+2Nbt)^{2Nd}$.

We claim that
\begin{equation}\label{eq:pairszero}
                        \tau(V_t V_t)^t=0\quad\text{in }B/I .
\end{equation}
In a product of $t$ elements of $\tau(V_tV_t)$ expand the $i$th
element using the representatives of level $i$. This is possible
by nesting. It is enough to show that
\[
                   \pi(x_1y_1)\cdots\pi(x_ty_t)=0
\]
for one such choice at each level. Expand the action of the
normalized integral in each $\pi$ by the coproduct. Each term
is a product of the form
\[
            x'_1\, (y'_1x'_2)(y'_2x'_3)\cdots(y'_{t-1}x'_t)\,y'_t ,
\]
where $x'_i\in H\cdot x_i$ and $y'_i\in H\cdot y_i$.

Apply Theorem~\ref{thm:interval} to the $t-1=Nd$ middle
factors, with the $i$th module equal to the span of the products
$(H\cdot y_i)(H\cdot x_{i+1})$. Every nonempty interval of
these factors ending at position $j$ has product space contained
in $D_j V_{j+1}$, since its final letter lies in $V_{j+1}$ and
all earlier letters belong to $C_j$. Its invariant component
therefore multiplies into $I$, by the defining condition for
$V_{j+1}$ and equivariance of multiplication. In every term of
\eqref{eq:images} we get $d$ consecutive factors in $I$, giving
zero. This proves \eqref{eq:pairszero}.

\begin{proof}[Proof of Theorem~\ref{thm:almost}]
Apply Lemma~\ref{lem:pairs} to $V_t$ and let $J=A^\sharp U A^\sharp$.
This ideal is $H$-stable and contains $U$. Since $\tau$ on $J^H$
is reduction modulo $I$, we have $(J^H)^t\subseteq I$ by
\eqref{eq:pairszero}. Hence $(J^H)^{td}=0$. Applying
Theorem~\ref{thm:hopf} to $J$ gives $J^{Ntd}=0$.
\end{proof}

\section{Standard identities}\label{sec:pi}

We conclude with a numerical consequence for polynomial identities.
Write $s_j$ for the alternating sum of all words in $j$ distinct
variables, each used once. We keep $A$ unital and $H$ semisimple
of finite dimension $N$.

\begin{theorem}\label{thm:pi}
If $A$ is semiprime and $A^H$ satisfies $s_{2b}=0$ for some $b\ge1$,
then $A$ satisfies $s_{2Nb}=0$. The factor $N$ is best possible.
\end{theorem}

\begin{proof}
We first work over an algebraically closed field. Suppose $V$ is a
finite-dimensional simple $A$-module of dimension $r$. We show that
$r\le Nb$ without any semiprimeness assumption.

Put $B=A\#H$. The finite-dimensional induced module $B\otimes_A V$
is nonzero. In fact $B$ is free as a right $A$-module with the
product coordinates $(1\#h)(a\#1)$. The change of coordinates
$h\otimes a\mapsto(h_{(1)}\cdot a)\otimes h_{(2)}$ has inverse
$a\otimes h\mapsto h_{(2)}\otimes(\mathcal S_H^{-1}(h_{(1)})\cdot a)$.
Here we use bijectivity of the antipode for finite-dimensional Hopf
algebras \cite{Mont}. Take a simple quotient $S$ of this induced
module. The image of $1\otimes V$ is a copy of $V$ upon restriction
to $A$, since it generates $S$.

For a finite-dimensional $B$-module $T$ write $F(T)=T\otimes H$,
using the action
\[
        (a\#h)(u\otimes x)=((a\#h_{(1)})u)\otimes h_{(2)}x.
\]
The functor is exact, $F^2(T)\simeq F(T)^{\oplus N}$ by the regular
module identity, and $T$ is a summand of $F(T)$ because the trivial
module splits off $H$. Restricted to $A$, $F(T)$ is $T^{\oplus N}$.

Every simple factor of $F(S)$ contains $V$ as a composition factor
upon restriction to $A$. To see this, call a simple $B$-module
\emph{absent} if its restriction lacks this factor. If $T$ is absent,
so are all composition factors of $F(T)$. Let $z$ be the total
dimension, with multiplicity, of the absent factors in $F(S)$.
In $F^2(S)$ these factors contribute $Nz$, while the occurrence of
$S$ in $F(S)$ contributes at least another $z$. But the total is
$Nz$. Thus $z=0$.

Consequently the length of $F(S)$ is at most $N\dim S/r$.
For any simple $B$-module $T$ occurring here, $T^H$ is either zero
or simple over $A^H$. Indeed any nonzero invariant $u$ generates
$T=Au$, and averaging gives $T^H=A^H u$. By the density theorem
and the Amitsur--Levitzki theorem \cite{AL}, $\dim T^H\le b$.
The invariants functor is exact and $\dim F(S)^H=\dim S$, the last
identity following from
$\operatorname{Hom}_H(K,S\otimes H)\simeq\operatorname{Hom}_H(S^*,H)$
and the multiplicities in the regular module. Hence
\[
                        \dim S\le b\,N\dim S/r,
\]
which proves the assertion about $r$.

Now return to the original field. The criterion of Bahturin and
Linchenko \cite{BL}, also stated in \cite[Theorem~2.13]{Lomp},
and \eqref{eq:whole} show that $A$ is a PI-algebra.
As it is semiprime, it embeds in a product of its prime factors.
By Posner's theorem \cite{Posner}, each prime factor embeds in a
finite-dimensional central simple algebra over the fraction field
of its center, obtained by central localization. Over an algebraic
closure of that field the resulting matrix algebra is a quotient
of the scalar extension of $A$. The invariant subalgebra commutes
with this extension and $s_{2b}$ is multilinear. Thus the matrix
size is at most $Nb$ by the first part of the proof.
The Amitsur--Levitzki theorem gives the required identity in every
factor.

For sharpness, grade the full matrix algebra of size $Nb$ by $C_N$
using $N$ distinct labels, each repeated $b$ times, as in
Theorem~\ref{thm:hopf}. For $H=K^{C_N}$ the invariants form a
product of $N$ matrix algebras of size $b$.
\end{proof}

\section*{AI USE DECLARATION}
OpenAI Codex developed the arguments and drafted and revised all
sections of this paper. Its contributions include the increment
calculation in Section~\ref{sec:finite}, the tensor product
estimate and the proof by counting invariant prefixes in
Section~\ref{sec:paths}, the applications to nilpotent ideals
and smash products in Sections~\ref{sec:transfer}--\ref{sec:smash},
the matrix elimination argument in Section~\ref{sec:jac},
the categorical extensions in Section~\ref{sec:module}, and
the finite-codimension and polynomial identity arguments in
Sections~\ref{sec:almost}--\ref{sec:pi}. It also assisted with
the literature search, prepared the references and wrote the
ancillary finite examples in \texttt{anc/check.py}. The qualitative
predecessor \cite{Ai} was consulted in developing the Hopf algebra
argument. No proof depends on a computer calculation.

\end{document}